\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[letterpaper,textwidth=5.8in,textheight=8.65in,centering]{geometry}
\usepackage{tikz}
\usepackage[unicode,hidelinks]{hyperref}

\hypersetup{
  pdftitle={Polynomial dependence in the Erdős–Pósa theorem for planar minors},
  pdfauthor={James Chang},
  pdfsubject={Packing and covering vertex-disjoint minor models},
  pdfkeywords={Erdős–Pósa property, graph minors, treewidth, expansion}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\tw}{tw}
\newcommand{\av}{\overline{d}}
\newcommand{\EP}{Erd\H{o}s--P\'osa}
\newcommand{\mbib}[2]{\href{https://doi.org/#1}{\emph{#2}}}

\begin{document}
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\title[The Erd\H{o}s--P\'osa bound for planar minors]
      {Polynomial dependence in the Erd\H{o}s--P\'osa theorem\\
       for planar minors}
\author{James Chang}
\date{}

\begin{abstract}
Let $H$ be a nonempty planar graph on $h$ vertices, and let $k$ be the
maximum number of pairwise vertex-disjoint $H$-minor models in a graph $G$.
We prove that $h^{O(1)} k\log(k+1)$ vertices suffice to meet every
$H$-model in $G$, answering a question of Cames van Batenburg, Huynh,
Joret and Raymond. If $H$ is connected and $k>0$, we find a separation
of order $h^{O(1)}\log(\tw(G)+2)$ such that one side contains an
$H$-model but its interior does not. We also show that an $n$-vertex
graph of average degree at least $6r$ has a subgraph of treewidth at
least $r$ on $O(r^6\log(n+1))$ vertices, for every integer $r\ge1$.
\end{abstract}

\maketitle

\section{Packing and covering minor models}\label{sec:intro}

All graphs are finite, simple and undirected. An \emph{$H$-model} in a
graph $G$ is a family $(B_x:x\in V(H))$ of pairwise disjoint nonempty
vertex sets such that each $G[B_x]$ is connected and, for every $xy\in
E(H)$, some edge of $G$ joins $B_x$ to $B_y$. The $B_x$ are its
\emph{branch sets}; their union is its \emph{support}. Thus $H$ is a
minor of $G$ if and only if $G$ contains an $H$-model. For nonempty $H$,
write $\nu_H(G)$ for the maximum number of $H$-models with pairwise
disjoint supports, and $\tau_H(G)$ for the minimum number of vertices
meeting the support of every $H$-model in $G$.

For $H=K_3$ these are the maximum number of vertex-disjoint cycles and
the minimum size of a feedback vertex set, respectively. The theorem of
Erd\H{o}s and P\'osa~\cite{EP} bounds the latter by $O(k\log(k+1))$,
where $k$ is the former. Cames van Batenburg, Huynh, Joret and
Raymond~\cite[Theorem~1.1]{CHJR} proved that, for every planar graph $H$,
\[
  \tau_H(G)\le c(H)k\log(k+1),\qquad k=\nu_H(G).
\]
They asked whether $c(H)$ could be taken polynomial in $|V(H)|$.
The earlier decomposition and grid-minor theorems of Chekuri and
Chuzhoy~\cite{CCdecomp,CCgrid} give polynomial dependence on $|V(H)|$
at the expense of a higher power of the logarithm
(see the discussion following \cite[Theorem~1.1]{CHJR}).

\begin{theorem}\label{thm:main}
There are absolute constants $C,a>0$ such that, for every nonempty
planar graph $H$ on $h$ vertices and every graph $G$,
\[
  \tau_H(G)\le C h^a k\log(k+1),\qquad k=\nu_H(G).
\]
\end{theorem}

The host graph $G$ need not be planar. The proof gives $a=127$ using
the excluded-grid bound of Chuzhoy and Tan~\cite{CT}. We write $\log$
for the binary logarithm and $\ln$ for the natural logarithm.

\subsection*{The separation used in the proof}
Suppose that $H$ is connected and $k\ge1$. One might try to find an $H$-model
of small order, delete it and proceed by induction on $k$. Even for a
triangle this fails: in a long cycle every triangle model uses the entire
cycle. Deleting one vertex, however, leaves a path, which contains no
triangle model.

More generally, we seek disjoint sets $U,Z\subseteq V(G)$ such that
\begin{equation}\label{eq:pair}
  N_G(U)\subseteq Z,\qquad
  G[U]\text{ is $H$-minor-free},\qquad
  G[U\cup Z]\text{ contains an $H$-model}.
\end{equation}
Here $N_G(U)$ consists of the vertices outside $U$ with a neighbour
in $U$. We allow $U=\varnothing$. We may delete $U\cup Z$ for the
packing and pay only $|Z|$ for the cover. Indeed, a model avoiding $Z$
has connected support and hence cannot meet both $U$ and
$V(G)\setminus(U\cup Z)$.

To bound $|Z|$ in Lemma~\ref{lem:separation}, we choose a smallest set $X$ such that the components
of $G-X$ are $H$-minor-free and each has at most $d$ neighbours
in $X$, where $d$ is polynomial in $h$. Contract these components to
single vertices. If the resulting graph, or a further contraction of
disjoint stars, has a dense subgraph,
Sections~\ref{sec:dense} and~\ref{sec:local} give a small model there.
We lift the model through the stars and put the vertices of $X$ it
uses into $Z$. For each contracted component in the model, we add
only its neighbours in $X$ to $Z$; we need no bound on the order of
the component itself.

The comparison between completing a neighbourhood to a clique and
retaining a star comes from the wheel-minor argument of Aboulker
et al.~\cite[\S3, Claims~3.2 and~3.3]{Wheel} and the planar-minor
argument of Cames van Batenburg et al.~\cite[\S8, Claims~1 and~2]{CHJR}.
We apply it twice in the sparse case, first to the vertices of $X$
and then to the components with large boundary. This gives a group
of vertices of $X$ whose neighbourhood can be controlled. Unless
it gives a pair as in~\eqref{eq:pair}, a few bags of a tree
decomposition can replace the group, contradicting the minimum
cardinality of $X$.

\subsection*{Treewidth}
A tree decomposition of $G$ consists of a tree and a vertex set of $G$,
called a bag, at each node. The bags containing a given vertex induce
a nonempty subtree, and for each edge some bag contains both ends.
The treewidth $\tw(G)$ is the least possible maximum bag size minus one.
A bound on bag size passes to minors: when contracting an edge, identify
its ends in every bag, noting that their two subtrees intersect. We use
also that a graph of treewidth at most $w$ is $w$-degenerate. Indeed,
after pruning leaf bags contained in their neighbours, a vertex private
to a leaf bag has degree at most $w$; the one-bag case is immediate.
The same argument applies to every nonempty subgraph.

\section{Small subgraphs of large treewidth}\label{sec:dense}

For a nonempty graph $F$ put $\av(F)=2|E(F)|/|V(F)|$. We adapt
Montgomery's ball-growth and routing argument for logarithmically
small clique minors~\cite[Propositions~8 and~10 and Lemma~11]{Montgomery}.
For treewidth we need not extract a clique minor: it suffices to retain
a small graph in which no bag of size at most $r$ can separate the
chosen centres into components with at most half the centres each.

\begin{lemma}\label{lem:dense}
There is an absolute constant $C_0$ such that, for every integer $r\ge1$,
each $n$-vertex graph of average degree at least $6r$ has a subgraph of
treewidth at least $r$ on at most $C_0 r^6\log(n+1)$ vertices.
\end{lemma}

\begin{proof}
We have $n\ge2$. For $1\le x\le n$ put
\[
 f(x)=2+\frac{\ln x}{\ln n}-\frac{1}{1+\ln x}.
\]
Choose a nonempty induced subgraph $F$ maximizing $\av(F)/f(m)$, where
$m=|V(F)|$. Since $f$ is increasing and $1\le f\le3$, we have
$\av(F)\ge2r$. In particular $\tw(F)\ge r$ by degeneracy.
Fix a sufficiently large absolute constant $C_1\ge1$. If
$m<C_1(r+1)^6$, take $F$ itself. Since $(r+1)^6\le 2^6r^6$, a single
choice of $C_0$ will cover this case and the order bound below.
Assume henceforth that
\begin{equation}\label{eq:m}
 m\ge C_1(r+1)^6.
\end{equation}
All lower bounds on $m$ below can be met by one choice of $C_1$.

\smallskip
\noindent\emph{Expansion.}
We claim that every nonempty $S\subseteq V(F)$ of size $s\le m^{63/64}$
satisfies
\begin{equation}\label{eq:expansion}
 |N_F(S)|\ge\lambda s,\qquad
 \lambda=\frac{1}{1536}\left(\frac{\ln m}{\ln n}+\frac{1}{\ln m}\right).
\end{equation}
Since $\lambda\le1$, we need only consider $|N_F(S)|<s$. Write
$B=S\cup N_F(S)$ and $p=|B|$. Then $p\le2s\le m^{127/128}$.
By maximality and the monotonicity of $f$, $\av(F-S)\le\av(F)$.
Every edge lost on deleting $S$ lies in $F[B]$, whence
\[
 s\av(F)\le 2|E(F)|-2|E(F-S)|
 \le 2|E(F[B])|\le p\av(F)\frac{f(p)}{f(m)}.
\]
It follows that
\[
 \frac{|N_F(S)|}{s}
 \ge\frac{f(m)-f(p)}{f(p)}
 \ge \frac{1}{384}\left(\frac{\ln m}{\ln n}
                       +\frac{\ln m}{(1+\ln m)^2}\right)
 \ge\lambda.
\]
The middle inequality uses $\ln(m/p)\ge(\ln m)/128$ and $f(p)\le3$.

Set $R=\lceil4\ln m/\lambda\rceil+1$. The two summands in
\eqref{eq:expansion} give, respectively,
\begin{equation}\label{eq:twoR}
 R=O(\log n)\qquad\text{and}\qquad R=O((\ln m)^2).
\end{equation}
The first bound controls the final order; the second controls how many
vertices we may forbid while choosing paths. For disjoint sets $A,W$
in $V(F)$ with $A\ne\varnothing$ and $|W|\le\lambda |A|/2$, let
$B_R(A;W)$ be the vertices at distance at most $R$ from $A$ in $F-W$.
Then
\begin{equation}\label{eq:growth}
 |B_R(A;W)|>m^{63/64}.
\end{equation}
Indeed, so long as the current ball has size at most $m^{63/64}$, at
least half the lower bound in~\eqref{eq:expansion} survives the deletion
of $W$. Its size therefore grows by a factor of at least $1+\lambda/2$
per step. Since $\ln(1+\lambda/2)\ge\lambda/4$, continuing for $R$ steps
would give more than $m$ vertices.

\smallskip
\noindent\emph{Disjoint sets of small radius.}
We choose $\ell=\lfloor m^{12/64}\rfloor$ pairwise disjoint sets
$S_1,\ldots,S_\ell$, each of size $s_0=\lfloor m^{25/64}\rfloor$, such
that each $F[S_i]$ has radius at most $R$. If $W$ is the union of the
sets chosen so far, then $|W|\le \ell s_0\le m^{37/64}$. For large $m$
we can take a set $A$ of $\lfloor m^{38/64}\rfloor$ vertices outside $W$.
Since $\lambda\ge 1/(1536\ln m)$, we have $|W|\le\lambda|A|/2$.
The ball in~\eqref{eq:growth} is the union of the balls from the individual
vertices of $A$. One of these has more than $m^{63/64}/|A|\ge m^{25/64}$
vertices. The first $s_0$ vertices in a breadth-first search from its
centre in $F-W$ give the next set.

\smallskip
\noindent\emph{Paths between the sets.}
Starting afresh with $W=\varnothing$, choose paths as follows. For any
pair $i,j$ not yet joined for which $F-W$ contains an $S_i$--$S_j$
path of length at most $2R$, keep one such path and add all its vertices
to $W$. Stop when no further pair can be joined. The paths are
vertex-disjoint, but a path may meet sets other than its two end sets.
At termination,
\[
 |W|\le\binom{\ell}{2}(2R+1)
       =O\bigl(m^{24/64}(\ln m)^2\bigr)\le\lambda s_0/4.
\]
Thus $|S_i\setminus W|\ge s_0/2$ and~\eqref{eq:growth} applies to
each $S_i\setminus W$ with this same $W$. Counting incidences between
vertices and the resulting balls, we find a vertex in $u$ of the balls,
where
\[
 u\ge\ell m^{-1/64}\ge\tfrac12 m^{11/64}.
\]
Let $I$ be their index set. Every pair in $I$ was joined.
Indeed, its two balls meet in $F-W$. The two paths to their common
vertex give a walk of length at most $2R$ between the sets, and hence
a path that could have been added if the pair were unjoined.

\smallskip
\noindent\emph{A treewidth witness.}
Put $t=4r+1$. Since $11/64>1/6$, condition~\eqref{eq:m} ensures
$u\ge t$ for sufficiently large $C_1$. Choose $t$ indices in $I$
and keep the paths for all pairs of chosen indices. In each chosen
set join every end of these paths to a centre by a path inside the
set of length at most $R$. Let $P$ be the union of the centres and
the retained paths, including these internal paths. By~\eqref{eq:twoR},
\[
 |V(P)|\le t+\binom t2(4R+1)=O(r^2\log(n+1)).
\]

Suppose that $P$ has treewidth less than $r$. Apply the marked-bag
lemma (Lemma~\ref{lem:marked} below) to the $t$ centres with $q=2r+1$.
Since $t<2q$, deleting the vertices of at most one bag leaves components
with at most $2r$ centres each. Let $S$ be this set of at most $r$
deleted vertices. At most $r$ chosen sets meet $S$. Start at the centre of
a chosen set disjoint from $S$. At most $r$ further destinations
have their chosen path from this set meeting $S$, because the paths
between sets are vertex-disjoint. Every other centre in a chosen
set disjoint from $S$ can be reached along the two internal paths and
the path between the sets, all avoiding $S$. Including the starting
centre, its component contains at least $t-2r=2r+1$ centres, a
contradiction. Thus $\tw(P)\ge r$.
\end{proof}

\section{Density in graphs of bounded treewidth}\label{sec:local}

We shall apply Lemma~\ref{lem:dense} to a minor whose order may be large
even when its treewidth is small. The following two lemmas allow us to
replace the order by a bound on the bag size. We also use the first lemma
in the exchange argument of Section~\ref{sec:exchange}.

\begin{lemma}\label{lem:marked}
Suppose $F$ has a tree decomposition with bags of size at most $b$.
For $W\subseteq V(F)$ and an integer $q\ge1$, there is a union $Y$ of
at most $\lfloor |W|/q\rfloor$ bags such that every component of $F-Y$
contains fewer than $q$ vertices of $W$.
\end{lemma}

\begin{proof}
Place a mark for each vertex of $W$ at one node whose bag contains it.
Root the tree. While the remaining tree has at least $q$ marks, select
a deepest node whose remaining descendant subtree, including the node
itself, contains at least $q$ marks. Remove this subtree from the working
tree. The removed sets of marks are disjoint, giving the asserted bound.

In the original tree with just the selected nodes deleted, every component
has fewer than $q$ marks. Indeed, at each removal the remaining child
subtrees of the selected node have fewer than $q$ marks by maximality of
its depth. Earlier removals are separated from these subtrees by nodes
already selected. The final remainder also has fewer than $q$ marks.
Take $Y$ to be the union of the selected bags. For each component of
$F-Y$, the nodes whose bags meet that component form a connected subtree
avoiding the selected nodes, since the subtrees for adjacent vertices
intersect. This subtree contains the marks of all vertices of $W$ in
the component.
\end{proof}

\begin{lemma}\label{lem:density}
Let $F$ be a nonempty graph with a tree decomposition of bag size at
most $w\ge1$. Some nonempty induced subgraph of $F$ has at most $12w$
vertices and average degree at least $\av(F)/2$.
\end{lemma}

\begin{proof}
If $|V(F)|\le12w$, take $F$ itself. Suppose $m=|V(F)|>12w$.
Apply Lemma~\ref{lem:marked} with $W=V(F)$
and $q=\lfloor m/2\rfloor+1$ to obtain a set $S$ of size at most $w$
such that every component of $F-S$ has order at most $m/2$. Group the
components into two sets of vertices $A_1,A_2$, each of size at most
$2m/3$. To do this, take as $A_1$ a component of order at least $m/3$
if one exists. Otherwise add components to $A_1$ until its size first
reaches $m/3$. There are enough vertices outside $S$, and in either case
$m/3\le |A_1|\le 2m/3$.

The induced subgraphs on $A_1\cup S$ and $A_2\cup S$ cover all edges.
Their orders sum to $m+|S|$, and each is at most $2m/3+w\le3m/4$.
Consequently one of them has average degree at least
$\av(F)/(1+w/m)$. Repeat with that subgraph until its order is at most
$12w$. If $m_0,\ldots,m_{j-1}$ are the orders just before the successive
splits, then $m_{j-1}>12w$ and $m_{i+1}\le 3m_i/4$. Reading this
sequence backwards gives
\[
 \prod_{i=0}^{j-1}\left(1+\frac{w}{m_i}\right)
 \le \exp\left(\sum_{i=0}^{j-1}\frac{w}{m_i}\right)
 \le \exp\left(\frac{1}{12}\sum_{i=0}^\infty(3/4)^i\right)
 =e^{1/3}<2 .
\]
Thus the last subgraph has average degree at least $\av(F)/2$.
\end{proof}

\section{A boundary exchange for connected models}\label{sec:exchange}

We distinguish the bound $b$ on bag size for graphs excluding $H$ from
the bound $w$ for the host. Only $w$ occurs inside a logarithm.

\begin{proposition}\label{prop:width}
Let $H$ be a connected graph on $h\ge1$ vertices and let $b\ge h$ be an
integer such that every $H$-minor-free graph has treewidth less than $b$.
If $\tw(G)<w$ for an integer $w\ge1$, then
\[
 \tau_H(G)\le C_2 b^{14}\nu_H(G)\log(w+1)
\]
for an absolute constant $C_2$.
\end{proposition}

\subsection{Neighbourhoods under star contractions}\label{sec:stars}

A \emph{star contraction} contracts each of a family of pairwise
vertex-disjoint stars to a vertex, discarding loops and repeated edges.
The stars need not be induced, and we allow the empty family. We will
use the following sparsity condition on a graph $J$, with parameter
$D$:
\begin{equation}\label{eq:sparse}
 \begin{gathered}
 \text{Every nonempty subgraph of every star contraction of $J$}\\
 \text{has average degree less than $D$.}
 \end{gathered}
\end{equation}

The clique-to-star comparison of Aboulker et al.~\cite[\S3, Claim~3.3]{Wheel} and Cames van Batenburg et al.~\cite[\S8, Claim~2]{CHJR} gives the following consequence of
\eqref{eq:sparse}. Take disjoint sets $P,B\subseteq V(J)$
with $P\ne\varnothing$, and suppose each vertex of $B$ has at most $q$
neighbours in $P$, where $q\ge2$. Form a graph $J^*$ on $P$ by keeping
the edges of $J[P]$ and making $N_J(v)\cap P$ a clique for each $v\in B$.
Then
\begin{equation}\label{eq:torso}
 \av(J^*)\le qD/2.
\end{equation}
Indeed, for each vertex of $B$ having a neighbour in $P$, choose one
such neighbour uniformly at random and contract the vertex into it.
These are disjoint stars centred in $P$. Take the induced graph on the
resulting vertices of $P$. Each original edge of $J[P]$ remains, and
any other edge $xy$ of $J^*$ appears with probability at least $2/q$:
it suffices that one fixed common neighbour in $B$ choose $x$ or $y$.
Counting each edge only once gives an expected average degree of at least
$2\av(J^*)/q$, so~\eqref{eq:sparse} implies~\eqref{eq:torso}.

Suppose $X\subseteq V(J)$ and $V(J)\setminus X$ is independent. Call
the vertices of $X$ \emph{terminals} and the remaining vertices
\emph{centres}. For $S\subseteq X$ let $W(S)$ consist of $S$, its
neighbours in $X$, and all terminals sharing a centre with a member
of $S$.

\begin{lemma}\label{lem:neighbours}
Let $D,L$ be positive integers, $T=8DL$ and $d=16DTL$.
Suppose $X\ne\varnothing$, every centre has degree at most $d$, and
$J$ satisfies~\eqref{eq:sparse}. Then either
\begin{itemize}
\item there is a terminal $x$ with $|W(\{x\})|<d$, or
\item there is a set $S$ of $L$ terminals with $|W(S)|\le
(2D^2+2)d$.
\end{itemize}
\end{lemma}

\begin{proof}
Put $m=|X|$. Let $A$ consist of the centres of degree greater than $T$,
which we call large. If $I$ is the number of edges between $A$ and $X$,
then $|A|\le I/T$. Applying~\eqref{eq:sparse} to $J[A\cup X]$ gives
\[
 2I<D(m+|A|)\le D(m+I/T).
\]
Since $T\ge D$, it follows that $I<Dm$ and $|A|\le Dm/T$.

Let $J_X$ be the graph on $X$ obtained from $J[X]$ by making the
neighbourhood of every centre outside $A$ a clique. By~\eqref{eq:torso},
$\av(J_X)\le TD/2$. Call a terminal \emph{good} if it has at most $4D$
neighbours in $A$ and degree at most $4DT$ in $J_X$. At most $m/4$
terminals violate the first condition, and at most $m/8$ violate the
second. In particular at least $m/2$ terminals are good.

Write $A_x=N_J(x)\cap A$ for each good terminal $x$. If $A_x$ is empty
for some such $x$, then $|W(\{x\})|\le 1+4DT<d$. We may therefore
assume that every good terminal has a large neighbour. Form a graph $J_A$ on $A$ by making each $A_x$
a clique. For every nonempty $A'\subseteq A$, apply~\eqref{eq:torso}
with $P=A'$, with $B$ the good terminals, and with $q=4D$. The graph
so obtained is exactly $J_A[A']$, since the centres are independent.
Hence
\[
 \av(J_A[A'])\le 2D^2.
\]
Successively removing a vertex of minimum degree gives an ordering of
$A$ in which each vertex has at most $2D^2$ later neighbours.

Assign every good terminal $x$ to the first member of $A_x$ in this
ordering. Some centre is assigned at least
$m/(2|A|)\ge T/(2D)=4L$ terminals. Take any $L$ of them for $S$.
Every large centre adjacent to $S$ is either the chosen centre or one
of its later neighbours in $J_A$. Counting the vertices of $S$ and
their neighbours in $J_X$ first, we obtain
\[
 |W(S)|\le L(1+4DT)+(2D^2+1)d\le(2D^2+2)d .
 \qedhere
\]
\end{proof}

\subsection{Separations of small order}

\begin{lemma}[Small separation]\label{lem:separation}
Let $H$ be a connected graph and let $b\ge |V(H)|$ be an integer such
that every $H$-minor-free graph has treewidth less than $b$. If $G$
contains an $H$-model and has treewidth less than an integer $w\ge1$,
there are disjoint sets $U,Z\subseteq V(G)$ satisfying \eqref{eq:pair}
with $|Z|\le C_2 b^{14}\log(w+1)$ for an absolute constant $C_2$.
The set $U$ may be empty.
\end{lemma}

\begin{proof}
Set
\begin{equation}\label{eq:params}
 D=12b,\qquad L=16bD^2,\qquad T=8DL,\qquad d=16DTL.
\end{equation}
With $C_0$ as in Lemma~\ref{lem:dense}, let
\begin{align}
 s&=C_0 b^6\log(12w+1),\notag\\
 K&=\max\bigl\{(d+1)(3s+2|E(H)|),\ (2D^2+2)d\bigr\}.
 \label{eq:budget}
\end{align}
Since $d=O(b^8)$ and $|E(H)|\le b^2$, we have
$K=O(b^{14}\log(w+1))$. We show that there is a pair $U,Z$ satisfying
\eqref{eq:pair} with $|Z|\le K$.

Suppose no such pair exists. Choose $X\subseteq V(G)$ of minimum
cardinality subject to
\begin{equation}\label{eq:core}
 \text{each component $C$ of $G-X$ is $H$-minor-free and }
 |N_G(C)|\le d.
\end{equation}
Here $N_G(C)$ abbreviates $N_G(V(C))$. The choice $V(G)$ is feasible,
and $X$ is nonempty by connectedness of $H$. Contract each component
of $G-X$ to a single vertex to form $J$, keeping the edges within $X$.
As in Section~\ref{sec:stars}, the vertices of $X$ are terminals and the
contracted components are independent centres of degree at most $d$.

\smallskip
\noindent\emph{Sparsity of the contractions.}
We show that $J$ satisfies~\eqref{eq:sparse}. Suppose some subgraph of a
star contraction of $J$ has average degree at least $D$. This subgraph
is a minor of $G$, so it has a tree decomposition of bag size at most
$w$. By Lemma~\ref{lem:density} it has a subgraph on at most $12w$
vertices of average degree at least $D/2=6b$. Lemma~\ref{lem:dense}
gives a further subgraph of treewidth at least $b$ on at most $s$
vertices. By the hypothesis on $b$, it contains an $H$-model.

To lift the model through the star contraction, retain a spanning tree
of each branch set and one edge for each edge of $H$. These use at most
$s-h+|E(H)|$ edges in all. For each retained edge choose one edge of
$J$ projecting to it. For each vertex of the model take the centre
of the star contracted to that vertex and just those leaves that are
ends of chosen edges, or the vertex itself if it was not contracted. These sets are disjoint
and connected, and the chosen edges join them as required. Thus $J$
contains an $H$-model on at most
\[
 s+2(s-h+|E(H)|)\le 3s+2|E(H)|
\]
vertices. In particular, the number of leaves in an entire contracted
star does not enter the bound.

Take $U$ to be the union of the components of $G-X$ whose centres occur
in this model, and let $Z$ consist of the terminals of the model together
with $N_G(U)$. Expanding the centres gives a model in $G[U\cup Z]$,
whereas $G[U]$ is $H$-minor-free by~\eqref{eq:core} and connectedness of
$H$. Each centre contributes at most $d$ neighbours, so
$|Z|\le(d+1)(3s+2|E(H)|)\le K$. This contradicts our assumption and
proves~\eqref{eq:sparse}.

\smallskip
\noindent\emph{The exchange.}
Apply Lemma~\ref{lem:neighbours}. In its first case put $S=\{x\}$; in
its second case use the set $S$ given there. Write $W=W(S)$ and let $U$
be the union of the components of $G-X$ adjacent to $S$. By definition,
\begin{equation}\label{eq:separator}
 S\subseteq W\subseteq X,\qquad N_G(U)\subseteq W,\qquad
 N_G(U\cup S)\subseteq W\setminus S .
\end{equation}
See Figure~\ref{fig:exchange}. Again $G[U]$ is $H$-minor-free. Since
$|W|\le K$, the graph $F=G[U\cup W]$ must also be $H$-minor-free:
otherwise $U,W$ would be the forbidden pair.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 group/.style={draw,rounded corners=2pt,fill=white,minimum width=1.8cm,
 minimum height=.64cm,inner sep=3pt,font=\small},
 edge/.style={line width=.55pt,draw=black!85}]
 \fill[black!6,rounded corners=6pt] (-1.35,-1.25) rectangle (4.55,1.25);
 \node[group] (u) at (0,.68) {$U$};
 \node[group] (s) at (0,-.68) {$S$};
 \node[group] (w) at (3.27,0) {$W\setminus S$};
 \node[group] (r) at (6.88,.68) {$V(G)\setminus(X\cup U)$};
 \node[group] (x) at (6.88,-.68) {$X\setminus W$};
 \draw[edge] (u)--(s) (u)--(w) (s)--(w) (w)--(r) (w)--(x) (r)--(x);
\end{tikzpicture}
\caption{The five vertex classes in the exchange. A line denotes a
possible adjacency between classes. The shaded region induces $F$.
All edges leaving $F$ have an end in $W\setminus S$.}
\label{fig:exchange}
\end{figure}

We shall replace $S$ by a set $Y\subseteq V(F)$ such that
\begin{equation}\label{eq:replacement}
 |Y|<|S|,\qquad
 |V(B)\cap W|\le d-|Y|
 \quad\text{for every component $B$ of $F-Y$.}
\end{equation}
When $S=\{x\}$ one may take $Y=\varnothing$ since $|W|<d$. In the
other case $|S|=L$ and $\tw(F)<b$. Apply Lemma~\ref{lem:marked} to
$F,W$ with $q=d/2$, an integer by~\eqref{eq:params}. The resulting set
$Y$ satisfies
\[
 |Y|\le\frac{2b|W|}{d}\le (4D^2+4)b<L<d/2 .
\]
Each component of $F-Y$ contains fewer than $d/2$ vertices of $W$,
so~\eqref{eq:replacement} holds.

Put $X'=(X\setminus S)\cup Y$. Each component of $G-X$ not included
in $U$ remains a component of $G-X'$: it is disjoint from $Y$, has no
neighbour in $S$, and has no edge to $U$. Its boundary is unchanged.
Every other component $C'$ of $G-X'$ lies in $U\cup S$ and is therefore
$H$-minor-free. Let $B$ be the component of $F-Y$ containing $C'$.
By~\eqref{eq:separator}, each neighbour of $C'$ in $X'\setminus Y$
lies in $W\setminus Y$; the edge witnessing this adjacency also puts
that neighbour in $B$. Consequently
\[
 |N_G(C')|\le |V(B)\cap W|+|Y|\le d .
\]
Thus $X'$ satisfies~\eqref{eq:core}, although
$|X'|\le |X|-|S|+|Y|<|X|$. This contradiction proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:width}]
We induct on $\nu_H(G)$. If it is zero, then $\tau_H(G)=0$.
Otherwise let $U,Z$ be as in Lemma~\ref{lem:separation} and put
$G'=G-(U\cup Z)$. A model in $G[U\cup Z]$ is disjoint from any
packing in $G'$, so $\nu_H(G')\le\nu_H(G)-1$. In $G-Z$, the set
$U$ is a union of components and $G[U]$ is $H$-minor-free.
Since $H$ is connected, $\tau_H(G)\le |Z|+\tau_H(G')$.
Apply induction to $G'$, which inherits the bound $w$ on bag size,
and use $|Z|\le C_2 b^{14}\log(w+1)$.
\end{proof}

\section{The planar pattern bound}\label{sec:final}

Write $Q_g$ for the $g$-by-$g$ grid. We use two facts about grids.
First, every simple planar graph on $p$ vertices is a minor of $Q_{2p}$
by Robertson, Seymour and Thomas~\cite[(1.3) and (1.4)]{RST};
the case $p=1$ is immediate. Second, by the polynomial excluded-grid
theorem of Chekuri and Chuzhoy~\cite{CCgrid}, in the quantitative form
of Chuzhoy and Tan~\cite[Theorem~1.1]{CT}, there is an integer-valued
function $\gamma$ such that, for $g\ge2$,
\begin{equation}\label{eq:grid}
 \tw(G)\ge \gamma(g)\ \Longrightarrow\ Q_g\text{ is a minor of }G,
 \qquad g^2\le \gamma(g)\le C_3 g^9\log^{c_3}(g+1)
\end{equation}
for absolute constants $C_3,c_3>0$. We have increased the threshold
if necessary to ensure $\gamma(g)\ge g^2$.

We also use Alon's piercing theorem~\cite[Theorem~1.2]{Alon}. For a
graph $F$ of treewidth less than $b$ it gives
\begin{equation}\label{eq:alon}
 \tau_H(F)\le 2bh^2\nu_H(F).
\end{equation}
Indeed, apply the theorem to the family of subgraphs induced by the
supports of all $H$-models in $F$. Each is a union of $h$ connected
branch sets, possibly with further edges, so has at most $h$ components.
The packing and covering numbers of this family are precisely $\nu_H(F)$
and $\tau_H(F)$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume $k=\nu_H(G)\ge1$, the case $k=0$ being immediate. The disjoint
union of $k+1$ copies of $H$ is planar and is not a minor of $G$:
a model of this union would give $k+1$ disjoint $H$-models. Hence
\[
 \tw(G)<w:=\gamma\bigl(2(k+1)h\bigr).
\]
In particular, $\log(w+1)=O(\log(k+1)+\log(h+1))$.

To cover a possibly disconnected pattern, first cover the connected
graph $Q=Q_{2h}$. Since $H$ is a minor of $Q$, each $Q$-model contains
an $H$-model on a subset of its support. Thus $\nu_Q(G)\le k$.
Every $Q$-minor-free graph has treewidth less than $b:=\gamma(2h)$, and
$b\ge |V(Q)|$. Proposition~\ref{prop:width} gives a set $Z$ meeting
all $Q$-models with
\[
 |Z|\le C_2 b^{14} k\log(w+1).
\]
The graph $G-Z$ has treewidth less than $b$ and $\nu_H(G-Z)\le k$.
Thus~\eqref{eq:alon} covers the remaining models with at most
$2bh^2 k$ more vertices. By~\eqref{eq:grid},
\begin{align*}
 \tau_H(G)
 &\le C_2 b^{14} k\log(w+1)+2bh^2k\\
 &= O\!\left(h^{126}\log^{14c_3+1}(h+1)\,k\log(k+1)\right).
\end{align*}
Here we used $\log(k+1)+\log(h+1)\le 2\log(k+1)\log(h+1)$
for $h,k\ge1$. Since $c_3$ is absolute, $\log^{14c_3+1}(h+1)=O(h)$.
In particular, $a=127$ suffices.
\end{proof}

\section*{Formalization}
The companion Lean~4.37.0 development uses the Lean standard library.
The declaration \texttt{ErdosPosa.Paper.cover\_bound} states
Theorem~\ref{thm:main} with exponent $127$ and the floor of the binary
logarithm. Its hypotheses include the grid universality result of
Robertson, Seymour and Thomas~\cite[(1.3) and (1.4)]{RST}, the ninth-power
excluded-grid bound of Chuzhoy and Tan~\cite[Theorem~1.1]{CT}, and
Alon's subgraph-piercing theorem~\cite[Theorem~1.2]{Alon}.

\end{document}